\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Ap}{\operatorname{Ap}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\uvec}{\mathbf{e}}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}

\title{Wilf's conjecture for \(m\le4e\)\\and a quadratic bound on counterexamples}
\author{Jason Collier}
\date{10 December 2026\\Version 2}
\hypersetup{pdftitle={Wilf's conjecture for m <= 4e and a quadratic bound on counterexamples},
  pdfauthor={Jason Collier}}

\begin{document}
\maketitle

\begin{abstract}
Let \(m\) and \(e\) denote the multiplicity and embedding dimension
of a numerical semigroup. We prove that every counterexample to
Wilf's conjecture satisfies \(25m>8e^2+12e\). The proof counts the
nontrivial splits of canonical Ap\'ery words and bounds the resulting
graph by a half-integral vertex cover. In the range \(m\le4e\), the
quadratic inequality reduces the cases beyond multiplicity \(24\) to
\(22\) pairs \((m,e)\). Two independent implementations exclude them
by exact checks of conductor residues and parent levels. This proves
Wilf's conjecture for \(m\le4e\) at every conductor.
\end{abstract}

\section{Introduction}

For a numerical semigroup \(S\ne\N=\{0,1,\ldots\}\), let \(m\) be its
least positive element, \(e\) the number of minimal generators, and
\(c\) its conductor. Write \(n=|S\cap[0,c)|\). Wilf's conjecture
asserts that \(W=en-c\ge0\) for every \(S\) \cite{Wilf}. The semigroup
\(\N\) satisfies the inequality with \(c=n=0\).

Eliahou proved Wilf's conjecture for \(c\le3m\) \cite{Macaulay}
and for \(m\le3e\) \cite{Graph}. He also proved it for \(m\le4e\)
under the hypothesis \(m\mid c\) \cite{Divsets}. Spirito
\cite[Theorem 5.2]{Spirito} proved a quadratic multiplicity criterion
with leading coefficient \(8/25\) for sufficiently large embedding
dimension when the second-smallest generator exceeds \((c+m)/3\).
The quadratic bound below applies at every conductor and embedding
dimension. Recent criteria of
Chatterjee, Mandal and Mohan use initial Ap\'ery quotients or
conditions on the generators \cite{CMM}. Here the edges of a graph
encode splits of canonical Ap\'ery words. Counting those splits
bounds the number of incidences in the downset of words, and the
number of elements below the conductor bounds the cover weight.

\begin{theorem}[Quadratic bound]\label{thm:quadratic}
If \(S\) violates Wilf's conjecture, then \(25m>8e^2+12e\).
\end{theorem}

\begin{theorem}[Computer-assisted]\label{thm:four}
Every numerical semigroup with \(m\le4e\) satisfies Wilf's conjecture.
\end{theorem}

Theorem~\ref{thm:quadratic} uses no enumeration and applies at
every ratio \(m/e\). In particular, for any fixed \(R\), a
counterexample with \(m/e\le R\) must have \(e<(25R-12)/8\).
Theorem~\ref{thm:four} uses the preprint
verification through multiplicity \(24\) \cite{Collier24} and the
finite check described below. The check starts with unrestricted
depth \(q=\lceil c/m\rceil\), excludes every \(q\ge15\), and explicitly
checks the smaller depths.

\section{Ap\'ery words and their split graph}

Write \(S=\langle m,g_1,\ldots,g_d\rangle\) minimally, with \(d=e-1\).
For each residue modulo \(m\), choose the least element of \(S\) in
that residue and its lexicographically least factorization over
\(g_1,\ldots,g_d\). These least elements form the Ap\'ery set
\(\Ap(S,m)\). Their factorizations omit \(m\), since subtracting \(m\)
would otherwise give a smaller element in the same residue.
Let \(B\subseteq\N^d\) be the chosen exponent vectors and let
\(w(x)=\sum_i x_i g_i\) for \(x\in B\).

The set \(B\) is a downset. For \(y\le x\in B\) coordinatewise,
\(w(y)-m\notin S\), since adding \(w(x-y)\) would otherwise give
\(w(x)-m\in S\). A lexicographically smaller factorization of
\(w(y)\) would give one of \(w(x)\) by adding \(x-y\). Thus \(y\in B\).
Minimality of the generators puts all unit vectors \(\uvec_i\)
in \(B\), and \(0\in B\). The map \(x\mapsto w(x)\bmod m\)
is bijective. Of the \(m\) words in \(B\), exactly \(H=m-e\)
have total degree at least two.

Call direction \(i\) open at \(x\in B\) if \(x+\uvec_i\in B\),
and call \(x\) a parent if it has an open direction. Let \(t\) be
the number of nonzero parents and \(I\) the total number of open
incidences. Join two nonzero parents \(x,y\) when \(x+y\in B\),
including a loop if \(x=y\). Let \(A\) count edges, with each
loop counted once.

\begin{lemma}[Split count]\label{lem:splits}
The graph satisfies \(H\le A\) and \(2I\le2d+3H+A\).
\end{lemma}

\begin{proof}
Every unordered split of a word \(u\) of degree at least two into
two nonzero subwords gives an edge. Both summands are parents
because each extends by a letter of the other. Each edge has a
unique sum. A word of support size \(s\ge2\) gives at least
\(2^{s-1}-1\ge2s-3\) splits by partitioning its support into
two nonempty parts, keeping all copies of each letter together.
A pure power of degree at least two gives at least one split,
which also bounds \(2s-3\). Thus there is at least one edge per
word, and \(A\ge\sum_{u:\,|u|\ge2}(2|\supp u|-3)\).
Assigning each open incidence to its upper word and the coordinate
removed gives \(I=\sum_{u\in B}|\supp u|\). The units contribute
\(d\) to this sum.
\end{proof}

\subsection{Levels and boundary contributions}

Put
\[
\begin{gathered}
q=\left\lceil c/m\right\rceil,\qquad
\rho=qm-c,\qquad M=(c+m-1)/m,\\
z_x=M-w(x)/m,\qquad \ell_x=\fl{z_x},\qquad f_x=z_x-\ell_x.
\end{gathered}
\]
Here \(0\le\rho\le m-2\), since \(c-1\notin S\) and every
nonnegative multiple of \(m\) is in \(S\).
The maximum of \(\Ap(S,m)\) is \(c+m-1\), so \(z_x\ge0\).
The progression \(w(x)+m\N\) contributes exactly \(\ell_x\)
elements below \(c\). The \(f_x\) permute the fractions
\(0,1/m,\ldots,(m-1)/m\). In particular,
\[
\ell_0=q,\qquad f_0=1-(\rho+1)/m,\qquad
n=\sum_{x\in B}\ell_x,\qquad \sum_{x\in B}f_x=(m-1)/2 .
\]
An open successor differs in value by more than \(m\), so
\(\ell_x\ge1\) at every parent. If \(x\ne0\), then \(w(x)>m\),
which gives \(\ell_x\le q-1\).

\begin{lemma}[Boundary estimate]\label{lem:boundary}
Let \(\mu_i(x)=(x_i+1)\one_{\{i\text{ is closed at }x\}}\) and
\(C=\sum_{x,i}\mu_i(x)\ell_x\). Then
\begin{equation}\label{eq:boundary}
d(t+1)\le C+I,\qquad C\le W-\frac{m-1}{2}+I-\frac{d\rho+I}{m}.
\end{equation}
If \(W<0\), then \(d(t+1)\le2I-(m+1)/2\).
\end{lemma}

\begin{proof}
Each of the \(t+1\) parents contributes at least one unit to \(C\)
per closed direction and one incidence to \(I\) per open direction.
A coordinate fibre in direction \(i\) has coordinates \(0,\ldots,k\)
for some \(k\). Along the fibre \(z_x\) decreases by \(g_i/m\)
per step. Summing \(z_x-x_i g_i/m\) along the fibre gives \(k+1\)
times the endpoint value of \(z_x\). Hence
\[
\begin{aligned}
 \sum_{x,i}\mu_i(x)z_x
  &= \sum_{x,i}(z_x-x_i g_i/m) \\
  &= e\sum_x z_x-mM = W+(e-2)(m-1)/2 .
\end{aligned}
\]
On closed directions \(\mu_i(x)\ge1\). Subtracting
\(\sum_{x,i}\mu_i(x)f_x\) bounds \(C\) above by
\(W-(m-1)/2+\sum_{(x,i)\,\mathrm{open}} f_x\).
The \(d\) open directions at \(0\) each have fractional part
\(1-(\rho+1)/m\). The other \(I-d\) contribute at most \(1-1/m\)
each. This gives \eqref{eq:boundary}. For \(W<0\), use \(W\le-1\)
and drop the nonnegative correction.
\end{proof}

\subsection{Half-integral covers}

On an edge \(x,y\), one has \(z_x+z_y=M+z_{x+y}\), which implies
\(\ell_x+\ell_y\ge q-1\), since \(f_x+f_y<2\).
Henceforth suppose \(W<0\). Eliahou's theorems give \(m>3e\)
and \(q\ge4\). Write \(u=m/e-1>2\), so \(H=eu\).
A fractional vertex cover assigns nonnegative weights whose sum
over the endpoints of each edge is at least one, counting both
endpoints of a loop. Let \(v\) be the minimum cover weight over
assignments with entries in \(\{0,\tfrac12,1\}\).

\begin{lemma}[Cover bounds]\label{lem:cover}
The weight \(v\) satisfies
\begin{equation}\label{eq:coverweight}
v<\frac{uq-t}{q-3}=u+\frac{3u-t}{q-3},\qquad A\le(t+1)v .
\end{equation}
A half-integral cover with \(a\) entries equal to one and \(b\)
equal to one half permits at most
\begin{equation}\label{eq:permitted}
J=at-\binom{a}{2}+\binom{b+1}{2}
\end{equation}
edges including loops.
\end{lemma}

\begin{proof}
Any fractional cover can be rounded to a half-integral one of
no greater weight. Cap the entries at one, which preserves the
cover constraints. Choose \(\theta\) uniformly on \((0,1/2)\).
Round entries below \(\theta\) to zero, above \(1-\theta\) to one,
and all others to one half. An edge with a zero endpoint has a
unit endpoint after rounding, and every other edge stays covered.
Each rounded entry has expected value equal to its capped weight.

Apply this rounding to \((\ell_x-1)/(q-3)\), a fractional cover
by the level sum inequality. Its total is at most
\((n-q-t)/(q-3)<(uq-t)/(q-3)\), since \(n<c/e\le q(u+1)\).
Summing the edge constraints counts each vertex at most \(t+1\)
times. Finally each permitted edge either meets one of the \(a\)
unit-weight vertices or has both endpoints among the \(b\)
half-weight vertices. Counting these pairs with repetition
gives \eqref{eq:permitted}.
\end{proof}

\section{The quadratic restriction}

\begin{proof}[Proof of Theorem~\ref{thm:quadratic}]
First suppose \(t<3u\). If \(q=4\), every edge meets a vertex of
level at least two. Let \(a>0\) count these vertices. The levels
sum to at least \(t+a\), giving \(t+a\le n-q<4u\).
Counting pairs which meet these vertices gives
\[
eu\le A\le at-\frac{a(a-1)}{2}
<a(4u+1/2)-\frac{3a^2}{2}\le\frac{(4u+1/2)^2}{6}.
\]
Dividing by \(u>2\) gives \(e<25u/8+5/4\).
If \(q\ge5\), then \eqref{eq:coverweight} gives \(v<(5u-t)/2\).
For \(t<5u/2\) use \(A\le t(t+1)/2\). For \(t\ge5u/2\)
use \(A<(5u-t)(t+1)/2\), whose right hand side decreases on
that range. Evaluating both at \(t=5u/2\) gives
\(A<25u^2/8+5u/4\). Hence \(e<25u/8+5/4\) again.
Since \(u=m/e-1\), both depth cases give
\begin{equation}\label{eq:small-t}
25m>8e^2+15e \qquad (t<3u).
\end{equation}

Now suppose \(t\ge3u\), when \eqref{eq:coverweight} gives \(v<u\).
Substitute \(b=2(v-a)\) in \eqref{eq:permitted}. The resulting
quadratic is convex in \(a\), so the larger of the endpoint values
on \(0\le a\le v\) bounds it above. Those values are
\[
2v^2+v,\qquad v(t+1/2)-v^2/2.
\]
The second is at least the first because \(t\ge3u>(5v+1)/2\).
It is increasing in \(v\) on \([0,u]\). Thus, for \(T=t+1\),
\[
eu\le A<uT-\frac{u(u+1)}2,\qquad T>e+\frac{u+1}{2}.
\]
Combining Lemmas~\ref{lem:splits} and \ref{lem:boundary} gives
\[
(d-u)T<2d-\frac{m+1}{2}+3eu-\frac{u(u+1)}2.
\]
If \(d>u\), substitute \(T>e+(u+1)/2\) and use
\(d=e-1,\ m=e(u+1)\) to get \(2e^2<(6e+1)u+4e-4\).
This last inequality also holds when \(d\le u\), since \(u\ge e-1\)
and its right-hand side is at least \(6e^2-e-5>2e^2\) for \(e\ge2\).
Substituting \(u=m/e-1\) gives
\begin{equation}\label{eq:large-t}
(6e+1)m>2e^3+2e^2+5e \qquad (t\ge3u).
\end{equation}
The bound \eqref{eq:small-t} implies the theorem directly.
For \eqref{eq:large-t}, the comparison is
\[
25(2e^3+2e^2+5e)-(6e+1)(8e^2+12e)
=e\bigl(2(e-15/2)^2+1/2\bigr)>0.
\]
\end{proof}

\section{Conductor residues in the four-times range}

Suppose in addition that \(m\le4e\).
Theorem~\ref{thm:quadratic} gives \(8e^2+12e<25m\le100e\), so
\(e\le10\) and \(m\le40\). We next derive conditions that retain
the complete dependence on \(\rho=qm-c\).

\begin{lemma}[Support bound]\label{lem:support}
Every word of \(B\) has support size at most three.
\end{lemma}

\begin{proof}
For \(x\ne0\), put \(V=\prod_i(x_i+1)\) and \(w=w(x)\).
All \(V\) subwords belong to \(B\) and have distinct residues.
A proper subword \(y\) has value \(w(y)<c\), since removing a
letter subtracts more than \(m\) and \(w\le c+m-1\).
The progression of \(y\) contributes \(\lceil(c-w(y))/m\rceil\)
elements below \(c\). Complementary subwords have values that sum
to \(w\), so the sum of all \(V\) values is \(Vw/2\).
Counting the contributions from the proper subwords gives
\[
mn\ge (V-1)c-(V/2-1)w\ge V(c-m+1)/2+m-1 .
\]
Since \(en<c\) and \(c>3m\), this implies \(V<3m/e\le12\).
Support size at least four would give \(V\ge16\).
\end{proof}

Call a pair of parents with level sum \(q-1\) weak and a pair
with level sum at least \(q\) strong. Every edge is one of
these two kinds. For a weak edge \(x,y\), the identity for
\(z_{x+y}\) gives
\[
f_x+f_y\ge1+f_0,\qquad 0\le m z_{x+y}\le\rho-1 .
\]
Indeed \(z_{x+y}=f_x+f_y-1-f_0\), and each \(f_x\le1-1/m\).
It follows also that \(f_x,f_y>f_0\). There are only \(\rho\)
such fractional parts, and the values \(m z_x\) are distinct
integers. Thus the weak edges can represent at most \(\rho\)
distinct sums.

\subsection{Cover bounds at every depth}

In addition to the first fractional cover of Lemma~\ref{lem:cover},
we can use the cover with entries
\[
\frac{\ell_x-1+\tfrac12\one_{\{f_x>f_0\}}}{q-2}.
\]
A strong edge has level sum at least \(q\), and a weak edge
receives a half-unit correction at both endpoints.
Take a minimum half-integral cover, with \(a\) unit entries,
\(b\) half entries, and \(p=e(2a+b)\). Its weight is bounded
above by the total of each fractional cover. Use
\(en\le qm-\rho-1\), the budget \(n-q\) for the sum of the
nonzero parent levels, and at most \(\min(t,\rho)\) corrections
in the second fractional cover. Clearing denominators gives
\begin{equation}\label{eq:depth}
(p-2H)q\le\min\bigl(3p-2(\rho+1+et),\
  2p-2(\rho+1+et)+e\min(t,\rho)\bigr).
\end{equation}

\subsection{Incidence bounds from an allowed graph}

Let an allowed graph on the \(t\) nonzero parents contain every
actual edge. Write \(J\) for its edge count and \(D_i\) for the
degree at vertex \(i\), with loops counted once. Necessarily
\(J\ge H\). If \(D_{(1)}\ge\cdots\ge D_{(t)}\) are the degrees in
decreasing order, define
\begin{equation}\label{eq:incidence}
I_*=\min\left(d+3H,\ d+2H+\fl{(J-H)/2},\
  d+\sum_{i=1}^{\min(d,t)}D_{(i)}\right).
\end{equation}
Then \(I\le I_*\). The first bound follows from
Lemma~\ref{lem:support}, and the second from
Lemma~\ref{lem:splits}. For the last, each open incidence
away from \(0\) gives an edge from a nonzero parent \(x\)
to the unit vector \(\uvec_i\) of its direction. Thus the degrees
of the unit vertices account for these incidences. One edge can
contribute to two incidences if its distinct endpoints are both
units. There are at most \(d\) unit vertices. For a fixed nonzero
parent, distinct open directions give distinct neighbors, so
there are at most \(\min(d,D_i)\) such directions. It follows that
\begin{equation}\label{eq:chargelower}
 C\ge C_*=\sum_{i=1}^t\ell_i\bigl(d-\min(d,D_i)\bigr).
\end{equation}

If \(J=H\), the actual graph equals the allowed graph and all edges
have distinct sum residues. In this case we use two additional
restrictions. If \(k\) vertices form a clique with all loops, their
\(k(k-1)\) ordered differences of distinct residues are nonzero
and distinct modulo \(m\). Indeed an equality of differences
would give an equality of allowed pair sums modulo \(m\), forcing
equality of the unordered pairs and hence of the ordered
differences' endpoints. Thus \(k(k-1)\le m-1\).
Also at most \(d\) graph vertices can have degree at least two.
To see this, every word of total degree at least two now has
exactly one unordered split. A word of total degree \(h\ge4\)
has splits with degrees \(1,h-1\) and \(2,h-2\).
A mixed cubic also has two splits, by choosing different letters
to remove. A nonzero parent of total degree at least two therefore
extends to a pure cube. It has to be a pure square and can only
have its own letter as a neighbor. Thus every vertex of graph
degree at least two is a unit word.

\section{Excluding the remaining pairs}

The verification through multiplicity \(24\) \cite{Collier24},
the theorem for \(m\le3e\) \cite{Graph}, and
Theorem~\ref{thm:quadratic} leave the \(22\) pairs of
Table~\ref{tab:pairs}. Both programs generate them by testing
\(25\le m\le40,\ 3e<m\le4e,\ 25m>8e^2+12e\).

\begin{table}[htbp]
\centering
\begin{tabular}{rrr}
\toprule
\(e\) & Multiplicities \(m\) & Number of pairs\\
\midrule
7 & \(25\)--\(28\) & 4\\
8 & \(25\)--\(32\) & 8\\
9 & \(31\)--\(36\) & 6\\
10 & \(37\)--\(40\) & 4\\
\midrule
 & Total & 22\\
\bottomrule
\end{tabular}
\caption{Pairs to check beyond multiplicity \(24\).}
\label{tab:pairs}
\end{table}

\subsection{The cover-first check}

The coarse bound in Lemma~\ref{lem:boundary} and the support
bound give
\(1\le t\le\fl{(4(d+3H)-m-1)/(2d)}-1\). For each pair and
each such \(t\), enumerate \(a,b\ge0\) with \(a+b\le t\).
The cover permits the graph of \eqref{eq:permitted}, with
degrees \(t\) at the \(a\) unit-weight vertices, \(a+b\)
at the \(b\) half-weight vertices, and \(a\) elsewhere.
Discard \(J<H\). At \(J=H\) apply the two restrictions above,
using that the \(a+b\) positive-weight vertices form a clique
with loops.

For \(\rho=0,\ldots,m-2\), combine \eqref{eq:boundary} with
\(W\le-1\) and substitute \(I_*\). The upper bound for \(C+I\)
increases in \(I\), so a necessary condition is
\begin{equation}\label{eq:precheck}
2md(t+1)\le4m I_*-m(m+1)-2(d\rho+I_*).
\end{equation}
If it holds, determine the range of integers \(q\ge4\)
satisfying \eqref{eq:depth}. A positive coefficient \(p-2H\)
gives a finite upper bound. A zero coefficient gives all depths
or none, and a negative coefficient gives a lower bound.
The program checks each case with integer arithmetic and verifies
that every nonempty range has a finite upper bound. There are
\(142\) distinct surviving tuples \((m,e,\rho,t,q)\), all with
\(q\le14\).

\subsection{The parent-level check}

For each surviving tuple put \(c=qm-\rho\),
\(n_*=\fl{(c-1)/e}\), and \(W_*=en_*-c\).
Enumerate nonincreasing lists \(\ell_1,\ldots,\ell_t\) in
\([1,q-1]\) with sum at most \(n_*-q\), since a counterexample
would have \(n\le n_*\). Sorting levels preserves the necessary
conditions. Form the allowed graph on the indices by allowing
every pair with level sum at least \(q-1\), including loops.
If \(J_{\rm s}\) and \(J_{\rm w}\) count the strong and weak
pairs, then \(J_{\rm s}+\min(J_{\rm w},\rho)\ge H\) is necessary.
In fact the actual graph represents \(H\) distinct sums, and
weak pairs account for at most \(\rho\) of them.
For each list passing this test, compute \(I_*,C_*\) from
\eqref{eq:incidence} and \eqref{eq:chargelower} using the graph
allowed by the level sums. By \eqref{eq:boundary}, a counterexample
must satisfy
\begin{equation}\label{eq:finalcheck}
2m C_*\le2m(W_*+I_*)-m(m-1)-2(d\rho+I_*).
\end{equation}
The Python program \texttt{residue.py} checks \(55{,}887\) lists.
Every list fails at least one of the necessary conditions.

\subsection{An independent enumeration}

The C++ program \texttt{depth\_audit.cpp} enumerates the level
lists directly for \(4\le q\le14\), before fixing \(\rho\).
It uses the budget \(\fl{(qm-1)/e}-q\), since \(\rho\ge0\).
A list with total level \(L\) can only admit residues in the interval
\[
\max(0,H-J_{\rm s})\le\rho
   \le\min(m-2,qm-e(q+L)-1).
\]
The program discards \(J_{\rm s}+J_{\rm w}<H\).
When \(J_{\rm s}+J_{\rm w}=H\), it applies the two restrictions
for equality using the allowed graph, in which all vertices with
\(2\ell_i\ge q-1\) form a clique with loops.
It tests \eqref{eq:finalcheck} at each remaining residue.
All \(5{,}113{,}247\) level lists are excluded.

For \(q\ge15\), it independently enumerates the cover graphs
and tests \eqref{eq:precheck}. The differences between the
left-hand side of \eqref{eq:depth} and each of its right-hand terms
have common slope \(p-2H\) in \(q\). For nonnegative slope,
\(q=15\) gives the smallest two differences over \(q\ge15\).
For negative slope both inequalities eventually hold.
The program checks both possibilities and finds zero cases
passing these tests at any depth \(q\ge15\).

\begin{proof}[Proof of Theorem~\ref{thm:four}]
A counterexample in the stated range would occur at a pair in
Table~\ref{tab:pairs} and have a depth and list satisfying the
necessary conditions above. Each of the two enumerations
excludes every such possibility.
\end{proof}

\paragraph{Reproducibility.}
Both programs are supplied with the manuscript. They use integer
arithmetic and generate the domain of the check from the same
multiplicity and embedding-dimension inequalities. The published
supplement for \cite{Collier24} supplies the separate multiplicity
census used at the small end. The
\href{https://github.com/JC8267/wilf-multiplicity-23/tree/main/wilf_4e}{companion repository}
also hosts the source and verification programs.

\paragraph{Computer and AI assistance.}
The proof of Theorem~\ref{thm:four} uses finite computer checks.
AI tools also assisted with mathematical exploration, proof
development, code preparation, and manuscript drafting and review.
The author is responsible for the work.

\end{document}